\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\LL}{\mathcal L}
\newcommand{\aaS}{\mathfrak a_s}
\newcommand{\tr}{^{\mathsf T}}
\DeclareMathOperator{\dist}{dist}

\title{Ap\'ery numbers and the $p$-adic valuations of Hilbert matrix eigenvalues}
\author{Sultan Zhanakhmetov\\ \small Independent researcher, Almaty, Kazakhstan\\
\small \href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\hypersetup{pdftitle={Apéry numbers and the p-adic valuations of Hilbert matrix eigenvalues},pdfauthor={Sultan Zhanakhmetov}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a prime $p$, the eigenvalues of every finite Hilbert matrix have integer $p$-adic valuations if and only if $p$ divides no Ap\'ery number. In this case we give all multiplicities by distances to powers of $p$. Otherwise the denominators are unbounded. If zero has multiplicity $d>1$ in a small block built from a rectangular Cauchy matrix modulo $p$, we construct, for each $a\ge1$, a dimension $n$ for which the characteristic polynomial of $H_n$ has an irreducible factor of degree $d^a$ over $\Q_p$. A root of this factor generates a totally ramified extension. For $p=5$ this gives a rational irreducible factor of degree at least $3^a$ in dimension $(5^{a+1}-1)/4$. The proof iterates a Schur complement while controlling the two sides of each reflected pair of residue classes.
\end{abstract}

\section{An arithmetic dichotomy}
The Cauchy determinant formula gives the sum of the eigenvalue valuations of a Hilbert matrix. How much can one say about the individual valuations? Already in dimension six at $p=5$, three eigenvalues have valuation $-1$ and three have valuation $-2/3$. For an odd prime $p$, we can decide whether any dimension admits a fractional valuation by checking the residues of $A_1,\ldots,A_{(p-1)/2}$ modulo $p$.

Write
\[
 H_n=\left(\frac1{u+v+1}\right)_{0\le u,v<n},\qquad
 A_j=\sum_{i=0}^j\binom ji^2\binom{j+i}i^2.
\]
Let $v=v_p$ on $\overline{\Q}_p$, with $v(p)=1$ and $v(0)=+\infty$. All eigenvalues are counted with algebraic multiplicity. Set
$\delta_q(n)=n-\dist(n,q\Z)$, using ordinary distance on the real line.

\begin{thm}\label{main}
For every prime $p$ the following conditions are equivalent.
\begin{enumerate}
\item $p\nmid A_j$ for every $j\ge0$.
\item For all $n\ge1$ every eigenvalue of $H_n$ has integer valuation.
\item The reduced denominators of these valuations are bounded uniformly in $n$.
\end{enumerate}
Under these conditions, for every integer $b\ge0$,
\begin{equation}\label{count}
 \#\{\lambda\text{ of }H_n:v(\lambda)\le-b\}=\delta_{p^b}(n).
\end{equation}
\end{thm}

The primes in condition 1 form OEIS A133370 \cite{oeis}. Rowland and Yassawi \cite[Open question 3.26]{ry} asked whether there are infinitely many such primes. Malik and Straub \cite[Conjecture 6.3]{ms} predict a relative density of $e^{-1/2}$ among primes. By Theorem~\ref{main} the same question and the same density conjecture apply verbatim to the primes in condition 2. Neither distribution problem is settled here.

For odd $p$ and $0\le j\le(p-1)/2$ define over $\F_p$
\begin{equation}\label{block}
 C_j=\left(\frac1{u+v+1}\right)_{0\le u\le j,\ 0\le v<j},
 \qquad D_j=\begin{pmatrix}0&C_j\\C_j\tr&0\end{pmatrix}.
\end{equation}
Write $d=d(p,j)$ for the multiplicity of zero in the characteristic polynomial of $D_j$. For $j=0$ take $D_0=(0)$.

\begin{thm}\label{tower}
Suppose $1\le j\le(p-1)/2$ and $p\mid A_j$. Then $d$ is odd and at least three. Put $N_{-1}=0$, $N_0=1$ and $N_a=1+j\sum_{k=1}^a p^k$. For $a\ge0$ the full list for $p^a H_{N_a}$ is
\begin{equation}\label{list}
 s_i=\frac{1-d^{-i}}{d-1}
 \quad\text{with multiplicity}\quad
 m_i=d^i(N_{a-i}-dN_{a-i-1}),\qquad 0\le i\le a.
\end{equation}
The $d^a$ eigenvalues at $s_a$ form one irreducible factor over $\Q_p$, and adjoining any one of them gives a totally ramified extension. For $H_{N_a}$ subtract $a$ from each valuation.
\end{thm}

\begin{cor}\label{five}
For $n=(5^{a+1}-1)/4$ the characteristic polynomial of $H_n$ has an irreducible factor over $\Q$ of degree at least
$3^a=((4n+1)/5)^{\log_5 3}$.
\end{cor}
\begin{proof}
Take $p=5$, $j=1$. Here $A_1=5$ and $d=3$ by the dimension bound. Scaling preserves degrees, and a rational irreducible factor containing a root has degree at least its local degree.
\end{proof}

\paragraph{Strategy of the proof.}
The top power of $p$ in the denominators pairs residue classes by reflection. Each unbalanced pair leaves one coordinate after elimination. The squared norm of a shifted Legendre coefficient vector determines whether this coordinate contributes a simple zero. For a spectral parameter of valuation $s$, elimination changes the valuation to $ds-1$ when $ds>1$. The main issue is to keep the error small enough on successive eliminations. Sections~3 and 4 prove this by distinguishing entries on the same side of a pair from those crossing it. Section~5 reads the multiplicities from the resulting piecewise linear functions and treats $p=2$ separately.

\section{The finite test and the Cauchy blocks}
By Gessel's Lucas congruence \cite[Theorem 1]{g} and the reflection observed by Rowland \cite[Lemma 6.2]{ms},
\[
 A_n\equiv\prod_i A_{n_i}\pmod p,\qquad
 A_j\equiv A_{p-1-j}\pmod p\quad(0\le j<p),
\]
where $n_i$ are the base-$p$ digits of $n$. The product reduces the divisibility question to single digits. For the reflection, the summand at $t<p$ is
\[
 \left(\prod_{b=0}^{t-1}\frac{(j-b)(j+b+1)}{(b+1)^2}\right)^2,
\]
which vanishes for $t>j$ and is unchanged modulo $p$ by replacing $j$ with $p-1-j$. For odd $p$ this leaves only $1\le j\le(p-1)/2$ to check. For $p=2$ the two digit values $A_0=1$ and $A_1=5$ are odd.

\begin{lem}\label{leg}
The kernel of $D_j$ is a line, and $d=1$ precisely when $p\nmid A_j$.
\end{lem}
\begin{proof}
All maximal minors of $C_j$ are units by the Cauchy determinant formula, since $2j<p$. Set $z_i=(-1)^i\binom ji\binom{j+i}i$. The polynomial
\[
 \sum_{i=0}^j z_i x^i=\frac1{j!}\frac{\mathrm d^j}{\mathrm d x^j}\big[x^j(1-x)^j\big]
\]
has value $(-1)^j$ at one. Here $\mathrm d/\mathrm d x$ denotes differentiation. Integration by parts against $1,x,\ldots,x^{j-1}$ over $[0,1]$ gives $C_j\tr z=0$ over $\Q$, hence over $\F_p$. It follows that $\ker D_j$ is spanned by $(z,0)$ and $\operatorname{im} C_j=z^\perp$. The identity
\[
 \det(XI-D_j)=X\det(X^2I-C_j\tr C_j)
\]
shows that $d$ is odd. The Gram matrix is singular exactly when $z$ belongs to the image of $C_j$, equivalently when $z\tr z=A_j=0$ in $\F_p$.
\end{proof}

\paragraph{Example: why thirds occur at $p=5$.}
Reduce $5H_6$ modulo $5$. Only entries with $5\mid u+v+1$ survive. The classes $0$ and $4$ form the only pair of unequal sizes, with indices $\{0,5\}$ and $\{4\}$. Their block is $D_1$ with
\[
 C_1=(1,1/2)\tr,\qquad z=(1,-2)\tr,\qquad
 C_1\tr z=0,\qquad z\tr z=5\equiv0\pmod5.
\]
By Lemma~\ref{leg}, $d=3$. The other three indices form an invertible reversal matrix, so three eigenvalues of $5H_6$ are units and three have positive valuation. To determine the latter we also need the determinant. In the Cauchy formula for $\det H_6$ the squared differences contribute two factors of $5$ and the denominators contribute seven (five sums equal to $5$ and two equal to $10$). Hence $v_5(\det(5H_6))=6+2-7=1$. For a root of positive valuation $s$, the constant term of the characteristic polynomial has valuation one and the cubic term has valuation $3s$. The linear and quadratic coefficients vanish modulo $5$, while terms of higher degree have valuation greater than $3s$. Cancellation therefore requires $3s=1$. Subtracting one gives three copies each of $-1$ and $-2/3$ for $H_6$.

\paragraph{The general decomposition.}
Fix an odd prime and $q=p^a$ with $2n<pq$. Write
\[
 n=jq+t,\quad 0\le t<q,\quad r=\min(t,q-t).
\]
In $qH_n$ modulo $p$, class $b$ interacts only with $q-1-b$. The \emph{internal index} of $b+uq$ is its position $u$ in the increasing list of that class, starting at zero. The entry between $b+uq$ and $q-1-b+vq$ is $1/(u+v+1)$, also when the class is fixed. On equal-sized pairs and on the fixed class the square Cauchy matrices are invertible: the denominators and the nonzero row and column differences in the Cauchy formula are units.

The first $t$ classes have size $j+1$ and the rest have size $j$. A long class $b$ has a short partner exactly when $b<t$ and $q-1-b\ge t$, or equivalently $0\le b<r$. These $r$ pairs give \eqref{block}. Removing the first long coordinate from each leaves an invertible matrix, including when $j=0$ with the empty determinant taken as one.

\section{Residue classes and the error condition}
For $0\le h\le a$ put $m_h=q/p^h$. Separate denominators by exact valuation:
\[
 qH_n=\sum_{h=0}^a p^h B_h,\qquad
 (B_h)_{uv}=
 \begin{cases}
 m_h/(u+v+1)&v_p(u+v+1)=a-h,\\
 0&\text{otherwise}.
 \end{cases}
\]
Work over the ring of integers $\mathcal O$ of a finite extension of $\Q_p$ containing the parameter $x$, where $s=v(x)>0$. Write $\aaS=\{y:v(y)\ge s\}$.

At level $h$, take the orbits of $b\mapsto m_h-1-b$ on residues, retaining empty classes. A two-class orbit has two sides. A fixed class is treated as a one-class orbit.

Call two orbits of the same type if there is a bijection of classes preserving reflection and class sizes. Each such bijection identifies indices of the same rank within corresponding classes, starting at rank zero.

Define $\LL_h$ to consist of integral matrices supported within orbits whose blocks agree under every such identification, including swaps of equal sides. These identifications act by permutation matrices, so blockwise sums, products and transposes preserve the defining equalities.

For $B_h$ the entry between reflected classes at ranks $u,v$ is $1/(u+v+1)$ if $p\nmid u+v+1$ and zero otherwise. This rule depends only on the ranks, so $B_h\in\LL_h$.

\paragraph{Example of matching blocks.}
Take $p=5$, $q=25$ and $n=27$. At level $h=1$ we have $m_1=5$. The orbits are $\{0,4\}$, $\{1,3\}$ and $\{2\}$. In each of the first two orbits the class sizes are $(6,5)$ in the order shown. A matrix in $\LL_1$ must have identical $11\times11$ blocks on these orbits when the longer class comes first and each class is listed in increasing order. For instance, the entry at $(5,9)$ equals that at $(6,8)$, since both use rank one on each side. The fixed class $\{2\}$ carries a separate $5\times5$ block.

\begin{lem}\label{nested}
If $\ell\le h$ then $\LL_\ell\subseteq\LL_h$. For $r>0$ put $I=\{0,\ldots,r-1\}$ and $J=\{0,\ldots,n-1\}\setminus I$. The projection onto $I$ lies in $\LL_0$. Compression to $I$ takes $\LL_0$ to scalars and $\LL_h$ for $h\ge1$ into $\LL'_{h-1}$ for the smaller problem $(q',n')=(q/p,r)$.
\end{lem}
\begin{proof}
A level $\ell$ orbit lies inside one level $h$ orbit by reduction. Within a level $h$ class, refinement splits the rank according to its residue modulo $L=p^{h-\ell}$. Reflected subclasses have rank residues $c,L-1-c$, including in a fixed class. An identification at level $h$ therefore respects the finer orbits and the order within their classes. This proves the inclusion.

The set $I$ selects the first long index in each unbalanced pair. For $m=m_h$ let $b^*=m-1-b$ and let $e_b$ count indices of $I$ in class $b$. The full size is
\[
 \begin{cases}
 jq/m+e_b& n=jq+r,\\
 (j+1)q/m-e_{b^*}& n=(j+1)q-r.
 \end{cases}
\]
The second line follows by reflecting the missing final interval into $I$. Every identification in the smaller problem extends to the full classes, since $m'_{h-1}=m_h$ and the retained ranks form initial segments.
\end{proof}

Consider symmetric perturbations of the form
\begin{equation}\label{invariant}
 M=qH_n-xI_n+\sum_{h=0}^a p^{h+1}E_h,\qquad E_h=E_h\tr\in\LL_h.
\end{equation}
On a two-class orbit of level $h$ require both same-side blocks of $E_h$ to have entries in $\aaS$. On a fixed class only integrality is required. We assume
\begin{equation}\label{window}
 (d-1)s<1 .
\end{equation}
In particular the range for $d=1$ is all $s>0$.

\section{One Schur complement}
\begin{prop}\label{step}
Under \eqref{invariant}--\eqref{window}, $v(\det M)=0$ if $r=0$. For $r>0$,
\[
 v(\det M)=
 \begin{cases}
 rds&ds<1,\\
 r+v(\det M')&ds>1,
 \end{cases}
\]
where $M'$ has form \eqref{invariant} with the same error condition for $(q/p,r)$ and $s'=ds-1$.
\end{prop}
\begin{proof}
The case $r=0$ follows by reduction. Otherwise $a\ge1$ and $2r<q=pq'$. Put
\[
 M_0=B_0-xI_n+pE_0,\quad G=((M_0)_{JJ})^{-1},\qquad
 P_I=I_r,\quad P_J=-G(M_0)_{JI}.
\]
Here $P$ has $r$ columns. Both $(M_0)_{JJ}$ and $M_{JJ}$ have unit determinant by Section~2. Extend $G$ by zero rows and columns on $I$ to $\widehat G$, and $P$ by zero columns on $J$ to $\widehat P$. Both belong to $\LL_0$ by Lemma~\ref{nested} and uniqueness of inversion on $J$.

\paragraph{The inverse and the surviving scalar.}
On each two-class orbit the restriction of $(M_0)_{JJ}$ is off-diagonal modulo $\aaS$ with invertible square cross blocks. Its inverse is off-diagonal modulo the same ideal, by inverting the reduced matrix over $\mathcal O/\aaS$. This argument applies also to $s>1$. Each column of $P$ is supported on its own pair, with a common long vector $u$ and short vector $w$. We have $u_0=1$, $u\equiv z$ modulo the maximal ideal by Lemma~\ref{leg}, and $w\equiv0\bmod\aaS$. The last bound follows because the eliminated long rows have an invertible coefficient matrix on $w$ and coefficients in $\aaS$ on $u$.

By symmetry of the pairs, $P\tr M_0P=fI_r$. Write $P_0,f_0$ for the same construction with $E_0=0$. On a single pair, $f_0$ is the ratio of the determinant of the rational lift of $D_j-xI$ to the principal determinant deleting the first long coordinate. The latter is a unit. The former is odd in $x$, with unit coefficient at degree $d$ and coefficients divisible by $p$ below it. Since $ds<1+s$, the term of degree $d$ uniquely minimizes valuation. Moreover,
\[
 (f-f_0)I_r=P_0\tr(pE_0)P
\]
by the vanishing of the eliminated rows for each lift. Same-side entries of $E_0$ lie in $\aaS$, and every cross term uses a short component. Thus $v(f-f_0)\ge1+s$ and $v(f)=ds$.

\paragraph{Expansion.}
Set $V=\sum_{h=1}^a p^h(B_h+pE_h)$. Changing the first columns to $P$ and applying the transposed row operation gives the Schur complement
\begin{equation}\label{series}
 S=fI_r+P\tr(V-V\widehat G V+V\widehat G V\widehat G V-\cdots)P .
\end{equation}
The eliminated block is $(M_0)_{JJ}+V_{JJ}$ and its inverse has a convergent geometric expansion since $V$ is divisible by $p$. We have $v(\det M)=v(\det S)$. When $ds<1$, dividing by $f$ leaves the identity modulo the maximal ideal, proving the first formula.

\paragraph{Linear terms for $ds>1$.}
Put $U=\sum u_i$, $W=\sum w_i$ and $K=U^2-W^2$. This is a unit because $U$ reduces to $(-1)^j$ and $W$ to zero. We claim that
\begin{equation}\label{linear}
 P\tr B_hP=K B'_{h-1}+pF_h,\qquad h\ge1,
\end{equation}
where $F_h\in\LL'_{h-1}$ satisfies the same-side bound at $s$.

For $i,i'\in I$ put $\alpha=(i+i'+1)/m_h$ and $\beta=(i-i')/m_h$. First take two long indices $i+lq$ and $i'+bq$. Their denominator after division by $m_h$ is
\[
 \frac{i+lq+i'+bq+1}{m_h}=\alpha+(l+b)p^h .
\]
Since $h\ge1$, this is a $p$-adic unit exactly when $\alpha$ is a unit. Otherwise both the entry of $B_h$ and the entry of $B'_{h-1}$ vanish. In the unit case,
\[
 \frac1{\alpha+(l+b)p^h}-\frac1\alpha
 =\frac{-(l+b)p^h}{\alpha(\alpha+(l+b)p^h)}
 \in p^h\mathcal O .
\]
Summing with weights $u_lu_b$ gives $U^2(B'_{h-1})_{ii'}$ modulo $p^h$.

The analogous computation for two short indices replaces $\alpha$ by $-\alpha$ and $l+b$ by $l+b+2$, giving $-W^2(B'_{h-1})_{ii'}$. For each mixed weight $u_lw_b$ the two denominators are $\beta+(l+b+1)p^h$ and $-\beta+(l+b+1)p^h$. Their entries vanish if $\beta$ is not a unit, and otherwise their reciprocals cancel modulo $p^h$. The surviving coefficient is therefore $U^2-W^2=K$, as in \eqref{linear}.

On the same side of a two-class orbit $\alpha$ is nonintegral, so only mixed terms occur. Their errors after division by $p$ have valuation at least $h-1+s$. Membership follows from Lemma~\ref{nested}, since the compressed difference is entrywise divisible by $p$ and the defining equalities survive division.

\paragraph{Products and fixed classes.}
Group terms of length $k\ge2$ by the largest index $h$ among their $k$ factors $B_\ell+pE_\ell$. First remove all explicit powers $p^\ell$. Before compression, the product with $\widehat P\tr,\widehat P$ at the ends and $k-1$ intervening copies of $\widehat G$ lies in $\LL_h$. In particular every intermediate index in a nonzero contribution stays in the same level $h$ orbit.

If a residue is fixed at level $\ell\le h$, then $2b+1\equiv0\bmod m_\ell$ implies $2b+1\equiv0\bmod m_h$. Such a contribution is confined to the fixed class at level $h$. After compression it is still in the fixed class because $m'_{h-1}=m_h$. Here integrality suffices. In particular, no assertion about a change of side is needed inside that class.

Now restrict to a two-class orbit at level $h$. All finer orbits there have two classes, and their opposite sides reduce to opposite sides at level $h$. Modulo $\aaS$ each $B_\ell+pE_\ell$ and each $\widehat G$ exchanges sides, while $\widehat P$ and its transpose preserve them. The $2k-1$ exchanges force both same-side blocks to vanish modulo $\aaS$. The explicit power removed earlier has exponent at least $h+k-1$. After factoring out $p^{h+1}$ the remaining product is therefore integral and retains the bound. The linear error $P\tr E_hP$ satisfies it by the same argument with one exchange.

\paragraph{Rescaling.}
By convergence and closedness of the ideal, grouping \eqref{series} gives
\[
 S=fI_r+pK q'H_r+\sum_{h=1}^a p^{h+1}R_h.
\]
Here $R_h\in\LL'_{h-1}$ has the required bound at $s$ and is symmetric, since reversed products occur in the same group. Divide by $pK$. Then $x'=-f/(pK)$, $E'_{h-1}=R_h/K$ and $0<s'=ds-1<s$. The errors satisfy the bound at $s'$ and the determinant loses valuation $r$, as claimed.
\end{proof}

\paragraph{Iteration.}
Before applying Proposition~\ref{step} again, one must check \eqref{window} with the new block size $d'$ and parameter $s'$, that is, $(d'-1)s'<1$.

\section{Recovering the valuations}
As $s=v(x)$ varies, the generic valuation of the determinant is piecewise linear. Its breakpoints give the eigenvalue valuations, and the drops in slope give their multiplicities.

For the unperturbed matrix define
\[
 L_{q,n}(s)=\sum_{\lambda\text{ of }qH_n}\min(s,v(\lambda)).
\]
For rational $s>0$ distinct from the eigenvalue valuations this is $v(\det(qH_n-xI_n))$ whenever $v(x)=s$, by factorization. Its left slope at zero is $n$ by integrality. The drop in slope at any point counts the corresponding eigenvalues.

In each of the following applications the window is preserved. For generic rational $s$ in that window the determinant calculation is independent of the allowed errors: induct on $a$ in Proposition~\ref{step}, stopping at $r=0$ or $ds<1$ and excluding the finitely many preimages of $ds=1$. In particular, the smaller perturbed determinant has the same valuation as the unperturbed one at the new parameter. Excluding also preimages of eigenvalue valuations, we can use $L$ throughout. Continuity extends the resulting identities for $L$ to the boundaries. This does not require continuity of a chosen family of errors.

\subsection{Odd primes with no vanishing digit}
Here $d=1$ at every step. Start with $q$ the largest power of $p$ at most $2n-1$. For $r>0$ the formula is
\[
 L_{q,n}(s)=
 \begin{cases}rs&0\le s\le1,\\
 r+L_{q/p,r}(s-1)&s\ge1 .
 \end{cases}
\]
The slopes give $n-r$ copies of $-a$ for $H_n$, with the remaining valuations inherited from $H_r$. If $r=0$ all equal $-a$, including the terminal case $q=1$. This argument allows nonmaximal powers in the smaller problems. For $b<a$, the identity
$\dist(r,p^b\Z)=\dist(n,p^b\Z)$ proves \eqref{count} by induction. At $b=a$ the count is $n-r$ since the smaller normalized matrix is integral, and for $b>a$ both sides vanish.

\subsection{An exceptional digit}
For Theorem~\ref{tower}, $N_a=jp^a+N_{a-1}$ for $a\ge1$ and
$N_{a-1}\le1+(p^a-p)/2\le(p^a-1)/2$. This ensures that $2N_a<p^{a+1}$ and the same $j,d$ recur down to size one. Write $L_a=L_{p^a,N_a}$. For $0<s<1/(d-1)$ we have $L_0(s)=0$ and
\[
 L_a(s)=
 \begin{cases}
 dN_{a-1}s&ds\le1,\\
 N_{a-1}+L_{a-1}(ds-1)&ds\ge1.
 \end{cases}
\]
The drop at zero is $N_a-dN_{a-1}$. Every drop of $L_{a-1}$ at $t\ge0$ in the window moves to $(1+t)/d$ and is multiplied by $d$, including the drop at zero because the incoming slope at $1/d$ is $dN_{a-1}$. Iteration yields \eqref{list}. The multiplicities sum to $N_a$ by telescoping, excluding any further valuations outside the window.

For $a\ge1$, $s_a=(1+d+\cdots+d^{a-1})/d^a$ is reduced. The denominator divides the ramification index of the field generated by a root, hence its degree. All local conjugates have the same valuation and there are only $d^a$ roots there, counting multiplicity. Degree and ramification index must both equal $d^a$. The case $a=0$ is immediate. This proves Theorem~\ref{tower}. By the finite test every odd prime failing condition 1 of Theorem~\ref{main} therefore fails condition 3. Condition 2 implies condition 3 directly.

\subsection{The prime two}
Write $\det(I_n+tH_n)=\sum c_m t^m$. A term of $c_m$ chooses $m$ indices and a permutation $\pi$ of them. For $q=2^b$, $b\ge1$, the number of matches $q\mid i+\pi(i)+1$ is at most $\min(m,\delta_q(n))$. To see this, write $n=kq+t_0$ with $0\le t_0<q$. Then the sum over residues of the minimum of each class size and its reflected size is $kq+\max(0,2t_0-q)$. Summing the bounds over $b$ gives
\[
 v_2(c_m)\ge \Lambda(m)=-\sum_{b\ge1}\min(m,\delta_{2^b}(n)).
\]
We show uniqueness of a minimizing term at $m=n$ and all $m=\delta_{2^b}(n)$, meaning a term attaining $\Lambda(m)$. The cases $m=0$ or $n\le1$ are immediate. Let $Q$ be the largest power of two at most $2n-1$, $R=Q-n$ and $D=2n-Q$. Every positive target $m$ is at least $D$ by nesting of the lattices. Equality requires all $D$ matches modulo $Q$. They force the reflection $i\mapsto Q-1-i$ on $R\le i<n$, since $2n-1<2Q$. The remaining indices are below $R$ and for each power $q\le Q$ of two,
$\delta_q(n)=D+\delta_q(R)$ since $n+R=Q$. The remaining problem is exactly the corresponding equality problem at size $R$ and order $m-D$. Existence and uniqueness follow by induction, ruling out cancellation at the vertices of the convex function $\Lambda$. The Newton polygon of $\det(I_n+tH_n)$ has slopes $\Lambda(m)-\Lambda(m-1)$, equal to the eigenvalue valuations since its roots are negative reciprocals. This proves \eqref{count} and completes Theorem~\ref{main}.

\section{Larger blocks and finite checks}
There is a short test for the next possible block size. In the range of Theorem~\ref{tower} put $R_t=(j-t)(j+t+1)$ and let $\Gamma$ be the $j$ by $j+1$ matrix with entries $\Gamma_{tt}=R_t$, $\Gamma_{t,t+1}=(t+1)^2$ and zeros elsewhere. Define
\[
 \Pi_j(X)=\frac{\det(\Gamma\Gamma\tr+XI_j)}{(j!)^4},\quad
 w_i=z_i^2,\quad S_t=\sum_{i=0}^t w_i,\qquad
 T_j=\sum_{t=0}^{j-1}\frac{S_t^2}{(t+1)^4w_{t+1}} .
\]
\begin{prop}
Over $\Q$, $\Pi_j(0)=A_j$. When $p\mid A_j$ the following are equivalent over $\F_p$:
\[
 d\ge5,\qquad \Pi'_j(0)=0,\qquad T_j=0 .
\]
\end{prop}
\begin{proof}
The adjacent coefficient ratio gives $\Gamma z=0$. The signed maximal minors of $\Gamma$ form a kernel vector with initial entry $(j!)^2$, hence equal $(j!)^2z$ with the appropriate common sign. Cauchy--Binet proves the identity. Now work modulo $p$ and abbreviate $C=C_j$. There is a unique $y$ with $Cy=z$. It spans $\ker(C\tr C)$. By \eqref{block} and the characteristic polynomial in Lemma~\ref{leg}, $d\ge5$ exactly when zero is a multiple root for $C\tr C$. For a symmetric matrix with kernel line spanned by $y$, its adjugate is a nonzero multiple of $yy\tr$. Taking the trace shows that the multiple-root condition is $y\tr y=0$.

The matrix $\Gamma C$ is symmetric: in entry $(t,l)$ the differences with the transpose are $(R_t-R_l)/(t+l+1)=l-t$ and $((t+1)^2-(l+1)^2)/(t+l+2)=t-l$. Thus $C\tr \Gamma\tr y=\Gamma Cy=0$, so $\Gamma\tr y=cz$ for some $c\ne0$ by injectivity. Consequently $y$ spans $\ker(\Gamma\Gamma\tr)$, since $\ker \Gamma$ is a line. The same adjugate argument gives the derivative criterion. Multiplying component $i$ of $\Gamma\tr y=cz$ by $z_i$ and summing up to $t$ gives $R_tz_ty_t=cS_t$ by cancellation. Since $R_tz_t=-(t+1)^2z_{t+1}$, we have $T_j=y\tr y/c^2$.
\end{proof}

\paragraph{Checks independent of descent.}
The table lists the vertices after $(0,0)$ of the lower Newton polygon of $\det(I_n-tqH_n)$ computed modulo $p^M$ by upper Hessenberg similarity and the leading principal determinant recurrence. Pivots of minimum valuation allow integral elimination: after cancelling a common power of $p$, lift any solution of the reduced division congruence and use the inverse column operation. Each last ordinate is below $M$, so coefficients invisible at this precision lie above the chord joining the endpoints.
\begin{center}
\small
\begin{tabular}{rrrrl}
\toprule
$p$&$n$&$q$&$M$&Vertices after the origin\\
\midrule
5&26&25&7&$(23,0),(25,1),(26,2)$\\
5&36&25&17&$(3,0),(33,10),(35,11),(36,12)$\\
5&156&125&43&$(63,0),(102,13),(129,25),(156,38)$\\
11&661&121&62&$(493,0),(652,53),(661,57)$\\
17&919&289&58&$(763,0),(910,49),(919,53)$\\
\bottomrule
\end{tabular}
\end{center}
The first two rows exhibit denominator two outside the family of Theorem~\ref{tower}. The last three agree with \eqref{list} for $j=1,5,3$, respectively, and $d=3$.

\paragraph{Open question.}
Can $d\ge5$ occur? For odd primes $p\le500000$ and $1\le j\le(p-1)/2$, a scan using the Ap\'ery recurrence
\[
 (j+1)^3A_{j+1}=(2j+1)(17j(j+1)+5)A_j-j^3A_{j-1}
\]
with $A_0=1,A_1=5$ found $20709$ pairs with $p\mid A_j$. None gave $T_j=0$. If these residues were independent and uniform, the expected count would be $\sum 1/p\simeq1.0401$ over those pairs and the probability of zero hits would be $\prod(1-1/p)\simeq0.3420$. These assumptions and divergence of the sum are unproved. The finite search therefore leaves the question open.

\paragraph{Use of AI.}
ChatGPT assisted with developing the proofs, writing the computational checks and drafting the manuscript. Claude audited Proposition~\ref{step} and Sections~5--6 line by line, suggested the fixed-class argument in Section~4 and the Cauchy--Binet proof in Section~6, and independently reproduced the valuations for $p=5$ ($n=6,26,36,156$), $p=11$ ($n=56,63$) and $p=17$ ($n=52$).

\end{document}